\pdfoutput=1
\documentclass[10pt,letterpaper]{article}
\usepackage[margin=1in,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\usepackage{colonequals}
\definecolor{ink}{RGB}{19,72,91}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\numberwithin{equation}{section}
\title{Heat smoothing on Gaussian tails for $p>2$}
\author{}
\date{}
\hypersetup{pdftitle={Heat smoothing on Gaussian tails for p>2},
 pdfsubject={Hermite tails, Walsh tails and K-convex targets}}
\begin{document}
\maketitle
\vspace{-2.1em}
\begin{abstract}
For all $2<p<\infty$ we prove that the Ornstein--Uhlenbeck semigroup on the $L_p$ Hermite $d$-tail decays at rate $2d/p$, verifying the Gaussian version of the Mendel--Naor heat smoothing conjecture in this range. The coefficient $2/p$ is optimal uniformly over all dimensions and cutoffs. Using the scalar counterexamples of Heilman and Ivanisvili for $1<p<2$, we show that for every $1<p<\infty$ the dimension-free linear heat smoothing and generator estimates fail for the fixed $K$-convex target $\ell^{3/2}$ on both Gaussian space and the discrete hypercube.  This disproves all cases the $K$-convex Mendel--Naor heat smoothing conjecture.
\end{abstract}

\section{Statements}
Unless otherwise specified, let $2<p<\infty$ and $q\colonequals p/(p-1)$.
On standard Gaussian space $(\mathbb R^n,\gamma)$ put
$\mathcal N\colonequals x\cdot\nabla-\Delta$. On $\{-1,1\}^n$ with
its uniform probability measure, put $D\colonequals\sum_{i=1}^n D_i$,
where $D_i f(x)=(f(x)-f(x^{(i)}))/2$ and $x^{(i)}$ is obtained
from $x$ by flipping its $i$th bit, $\forall$ $1\leq i\leq n$, $\forall$ $x\in\{-1,1\}^n$, $\forall$ $f\colon\{-1,1\}^n\to\mathbb R$.
Write $A$ for the respective operator and $P_t=e^{-tA}$.
Both operators act by multiplication by the degree in their
respective Hermite and Walsh expansions. For a positive integer $d$,
a function $f\in L_p$ belongs to the $d$-tail if all its Hermite
coefficients (in Gaussian space) or Walsh coefficients (on the cube)
of degree less than $d$ vanish. The same definition applies to
vector-valued functions.

\begin{theorem}\label{thm:main}
For every real-valued $f$ in the Gaussian $d$-tail space,
\[
 \|P_t f\|_p\le e^{-2td/p}\|f\|_p\quad(t\ge0),\qquad
 \|\mathcal N f\|_p\ge(2d/p)\|f\|_p
\]
with the second inequality on the generator domain. Both inequalities
hold for functions taking values in a Hilbert space. In each inequality, $2/p$
is the largest coefficient valid simultaneously for all dimensions
$n$ and all positive integers $d$.
\end{theorem}

Mendel and Naor \cite[Remark~5.5, (106)--(107)]{MN} asked whether,
for every $1<p<\infty$, every real Walsh $d$-tail satisfies
$\|Df\|_p\ge c_p d\|f\|_p$ and $\|P_t f\|_p\le e^{-c_pdt}\|f\|_p$.
For scalar functions both estimates follow from Parseval's identity
when $p=2$. For $2\le p<\infty$, their Lemma~5.4 adapts Meyer's
Gaussian argument \cite[p.~193]{Meyer} to obtain a generator
bound of order $\sqrt d$.
Heilman, Mossel and Oleszkiewicz \cite[Theorems~1.2--1.3]{HMO}
proved the heat estimate for $d=1$ and, at every cutoff, for
$\{-1,0,1\}$-valued functions. Using complex hypercontractivity
\cite{IN,Wei}, Eskenazis and Ivanisvili \cite[Theorem~11, (24)]{EIC}
obtained decay of order $\exp(-c_p d\min\{t,t^{1/\beta_p}\})$,
where $\beta_p=(2/\pi)\arcsin(2\sqrt{p-1}/p)$.
For a linear rate with $\|f\|_{p+\epsilon}$ on the right see
\cite[Proposition~1.8]{DDF}.

In Gaussian space a dimension-free exponential decay estimate for
$d=1$ follows from \cite[Theorem~1.5]{CGR} or
\cite[Proposition~5.5]{HMO}. For a fixed cutoff the rate can exceed
$2d/p$. For instance, when $d=1$ and $p=4$, the rate $2/3$ follows
from \cite[Remark~3.2 and Proposition~5.5]{HMO}.
Eskenazis and Ivanisvili \cite[Corollary~2, Theorem~3 and Lemma~9]{EI}
proved a linear generator bound for polynomials on the Gaussian
line, establishing the generator form of the Gaussian conjecture
in one dimension. They also proved sharp bounds with rate $d$
for holomorphic polynomial tails on $\mathbb C^n$.
For real-valued functions with $1<p<2$, Heilman and Ivanisvili
\cite{HI} disproved both linear bounds in both settings.
In Section~\ref{sec:kconvex} we use their examples to show that,
for the fixed $K$-convex target $\ell^{3/2}$, both linear estimates
fail on Gaussian space and the discrete hypercube for every outer exponent
$1<p<\infty$, including $p=2$.  This disproves all cases the $K$-convex Mendel--Naor heat smoothing conjecture.

On the discrete hypercube, Cortooms \cite[Theorem~1]{C} proved
decay at rate $c_p d/(1+\log d)^2$ for $p>2$, establishing the
scalar heat smoothing conjecture up to a squared logarithmic
factor in $d$. Section~\ref{sec:cube} gives a linear rate
for functions symmetric in sufficiently large blocks and a comparison
for arbitrary block averages. Section~\ref{sec:encoding} proves a sharp
limitation on the Gaussian encoding used there.
Section~\ref{sec:schur} recovers Cortooms's order by a different
argument in which the squared logarithmic factor multiplies only the
contribution of $|f|^{p/2}$. The unrestricted scalar cube question
remains open in this paper.

\paragraph{The Gaussian covariance argument.}
The proof of Theorem \ref{thm:main} uses the disk of complex Gaussian laws from the September 2026
note curated by Ivanisvili \cite[Theorem~1 and Lemmas~2--3]{Iva}.
That note proves subharmonicity of regularized moments of a fixed
holomorphic polynomial for exponents at least two and deduces
$\|\mathcal N Q\|_p\le 4e d\|Q\|_p$ for $\deg Q\le d$,
answering the upper-bound question in \cite[Question~3 and (13)]{EIG}
in this range. For the related gradient estimate see also
\cite[Theorem~1.2]{CCLZ}. For the lower bound on tails we work at
$q<2$. We prove subharmonicity of the logarithm of a dual norm,
allowing the optimizing entire function to vary with the covariance.
A weighted projection estimate controls this variation.

\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\section{A dual norm on the disk}\label{sec:disknorm}
Take independent $X\sim\gamma$ and standard circular Gaussian
$W$ in $\mathbb C^n$ with $\mathbb E|W_i|^2=1$. For $|a|<1$
put $c=a^2$, $B=(1-|c|^2)^{-1}$. The law of
$Z=aX+\sqrt{1-|a|^2}\,W$ is
\[
 d\gamma_c=e^{-\varphi(c,z)}\,d\lambda(z)
 =\pi^{-n}B^{n/2}
 e^{-B(|z|^2-\Re(\bar c\,z\cdot z))}\,d\lambda(z),
\]
where $z\cdot z=\sum_i z_i^2$ and $\lambda$ is Lebesgue measure.
Indeed the Hermitian covariance is $I$ and the pseudocovariance
is $cI$. Write $\mathcal F_c$ for the entire functions of finite
$L^q(\gamma_c)$ norm $\|\cdot\|_{q,c}$. For $f\in L^p(\gamma)$ set
\[
 \Lambda_a(H)=\mathbb E[f(X)H(aX)],\qquad
 U(a)=\sup_{\|H\|_{q,c}\le1,\ H\in\mathcal F_c}|\Lambda_a(H)|.
\]
Circular averaging gives $\mathbb E[H(Z)\mid X]=H(aX)$, so
$U(a)\le\|f\|_p$ by H\"older.

\begin{proposition}\label{prop:disk-bound}
$\log U$ is subharmonic. Consequently for a Gaussian $d$-tail $f$,
\begin{equation}\label{eq:disk-main}
 |\Lambda_a(H)|\le |a|^d\|f\|_p\|H\|_{q,c}.
\end{equation}
\end{proposition}

For related positivity results for dual norms of holomorphic sections
see \cite[Theorem~1.1]{Ber} and \cite[Theorem~1.6]{DWZZ}.
For Taylor coefficient functionals on unweighted fibers and exponents
up to two see \cite[Proposition~6.4]{BGS}. Here the Gaussian potential
$\varphi$ is not jointly plurisubharmonic in $(c,z)$, as
\eqref{eq:covder} shows at $z=0$.

Set $\eta=q/2$. We will prove in Section~\ref{sec:curvature} that
for every nonzero $H\in\mathcal F_c$ with
$\int |H|^q e^{\epsilon|z|}d\gamma_c<\infty$ for some $\epsilon>0$
there is an entire $V$ with
\begin{equation}\label{eq:disk-curvature}
 \int|\varphi_c H-\eta V|^2 |H|^{q-2}d\gamma_c
 \le\int\varphi_{c\bar c}|H|^q d\gamma_c .
\end{equation}
Subscripts on $\varphi$ are Wirtinger derivatives. We take
the integrals with singular weights over the complement of the zero set of $H$.

\subsection{The optimizer}

For fixed $c$ write
\[
 s=\sqrt{2B/q},\qquad
 M(z)=\exp(B\bar c\,z\cdot z/q),\qquad
 h(y)=M(y/s) H(y/s),\qquad F(y)=e^{-|y|^2/2}h(y).
\]
Thus $\|H\|_{q,c}^q=C_c\|F\|_{L^q(d\lambda)}^q$ with
$C_c=B^{n/2}s^{-2n}/\pi^n$.  Submean on the unit ball applied at
zero to the entire function
$w\mapsto h(y+w)\exp(-w\cdot\bar y-|y|^2/2)$ gives
\begin{equation}\label{eq:disk-local}
 |F(y)|^q\le C_{n,q}\int_{|w-y|\le 1}|F(w)|^q\,d\lambda(w).
\end{equation}
In particular for $c=a^2$,
\begin{equation}\label{eq:disk-point}
 H(ax)=e^{b_a|x|^2}F(sax),\qquad
 b_a=\frac{|a|^2}{q(1+|a|^2)}<\frac{1}{2q}.
\end{equation}
These estimates imply a uniform integrable majorant for
$|f(x)H(ax)|$ on the respective unit balls as $a$ ranges over a
compact subset of $\{|a|<1\}$.

By \eqref{eq:disk-local}, unit balls are locally bounded uniformly
on compact parameter sets.  Normal families and Fatou's lemma give
a norming function when $U(a)>0$.  The same argument for $a_j\to a$,
using \eqref{eq:disk-point} and dominated convergence for the
functionals, gives upper semicontinuity of $U$.

Fix $a$ with $U(a)>0$, and take $\|H\|_{q,c}=1$ and
$\Lambda_a(H)=U(a)$, adjusting a constant phase.  We prove
\begin{equation}\label{eq:disk-decay}
                   \int |H(z)|^q e^{\epsilon |z|}d\gamma_c(z)<\infty
                   \quad\text{for some }\epsilon>0.
\end{equation}
All constants in this local argument may depend on $n,q,a$ and $f$.

In normalized coordinates use the conjugated Bargmann projection
$\Pi$ of \cite[Section~1.3, (1.17)]{GK}, with kernel
\[
 K(y,w)=\pi^{-n}\exp\!\big(y\cdot\bar w-(|y|^2+|w|^2)/2\big).
\]
It is bounded on every $L^r(d\lambda)$, $1\le r\le\infty$, since
$|K(y,w)|=\pi^{-n}e^{-|y-w|^2/2}$.  It is self-adjoint under
$L^q,L^p$ duality and reproduces $F$.  Indeed, after setting
$w=y+v$ in $(\Pi F)(y)$, the integral reduces to the Gaussian
average of the entire function
$v\mapsto e^{-|y|^2/2-v\cdot\bar y}h(y+v)$, which equals its value
at zero.  Its absolute convergence follows from the kernel bound.
Also $e^{|y|^2/2}(\Pi L)(y)$ is entire for $L\in L^q(d\lambda)$,
by local domination of the kernel and its derivatives.

Put $G=|F|^{q-2}F$, taking $G=0$ where $F=0$, and write
$\langle L,G\rangle=\int L\overline G\,d\lambda$.  First variation
of the norming identity, applied to the function corresponding
to $\Pi L$, gives
\[
 C_c U(a) \langle L,\Pi G\rangle
   =\int f(x)e^{b_a|x|^2}(\Pi L)(sax)\,d\gamma(x).
\]
For complex directions one takes the real variation and the
variation multiplied by $i$. More explicitly, differentiate
$\Re\Lambda_a(J)\le U(a)\|J\|_{q,c}$ at equality $J=H$.
The derivative of the norm in the direction corresponding to
$\Pi L$ is $C_c\Re\langle\Pi L,G\rangle$ since
$C_c\int|F|^q=1$. Consequently $g=\Pi G$ satisfies
$|g(w)|\le C e^{-\kappa |w|^2}$ for some $\kappa>0$.  In fact the
upper bound before applying H\"older is
\[
 C\int |f(x)|e^{b_a|x|^2-|sax-w|^2/2}\,d\gamma(x).
\]
The strict inequality $q b_a<1/2$ leaves a Gaussian in $x$ after
taking the $q$th power of the exponential factor against $\gamma$,
and completing the square proves the claim.  These bounds also
justify the kernel interchange.

For $R>0$ and $0<\delta\le 1$ let
$m(y)=\exp(\delta\min(|y|,R))$ and
$I=\int m|F|^q\,d\lambda$.  Since $\Pi F=F$,
\[
 I=\langle mF,g\rangle+\langle (m\Pi-\Pi m)F,G\rangle.
\]
The first term is at most $C I^{1/q}$ in modulus by weighted
H\"older and the decay of $g$.  For the second use
\[
 |m(y)-m(w)|\le
 \delta |y-w|e^{\delta|y-w|}m(y)^{1/p}m(w)^{1/q}.
\]
The kernel $|v|e^{|v|-|v|^2/2}$ is integrable. Young's
convolution inequality bounds the commutator pairing by
\[
 C\delta\|m^{1/p}G\|_p\|m^{1/q}F\|_q
          = C\delta I
\]
uniformly in $R$. This estimate is needed because the optimizer
is initially known to be integrable only for one fixed law.
Choose $\delta$ small and let $R\to\infty$ to obtain
\eqref{eq:disk-decay}.

\subsection{A local holomorphic section}

Take $V$ as in \eqref{eq:disk-curvature}.  It has the same type of
exponential moment as $H$, possibly with a smaller exponent.  Indeed
\[
 \int |V|^q e^{\epsilon' |z|}d\gamma_c
 \le
 \left(\int |V|^2 |H|^{q-2}d\gamma_c\right)^{q/2}
 \left(\int |H|^q e^{2\epsilon' |z|/(2-q)}d\gamma_c\right)^{1-q/2}.
\]
We will use polynomial truncations in the fixed coordinates
associated with $c$.  This avoids assuming that $H$ or $V$ belongs
to any neighboring fiber.

For $J=H,V$ denote the corresponding entire function in normalized
coordinates by $j$, with homogeneous Taylor terms $j_k$, and set
\[
 J_N(z)=M(z)^{-1}\sum_{k=0}^N j_k(sz).
\]
By \eqref{eq:disk-local} and exponential integrability,
$|j(y)|\le C e^{|y|^2/2-b|y|}$ for some $b>0$.  Fourier projection
in the common rotation gives the same bound for every $j_k$.
Cauchy's estimate at radius $2$ for $\zeta\mapsto j(\zeta y)$ also
gives $|j_k(y)|\le C 2^{-k}e^{2|y|^2}$.  Use this second bound on
$|y|\le b_0\sqrt k$ for small fixed $b_0>0$ and the first bound
outside to obtain
\begin{equation}\label{eq:disk-trunc}
              \|J-J_N\|_{q,c}\le C e^{-b_1\sqrt N}.
\end{equation}
Here a polynomial factor from summation can be absorbed by reducing
$b_1>0$.  Cauchy's estimate at radius $1/2$ gives the further bound
$|\sum_{k=0}^N j_k(y)|\le C 2^N e^{|y|^2/8}$.

For small $r>0$ choose $N=\lfloor r^{-1/4}\rfloor$, $R=r^{-1/4}$.
For $|t|\le r$ put
\[
 c_t=(a+t)^2,\qquad L_r(t)=H_N+2atV_N.
\]
In these fixed coordinates the density ratio
$d\gamma_{c_t}/d\gamma_c$ lies between
$\exp(\pm C r(1+|y|^2))$.  On $|y|>R$, the last Cauchy estimate
therefore gives $o(r^2)$ for the integral of $|L_r(t)|^q$ against
$\gamma_{c_t}$, uniformly in $t$.  On $|y|\le R$, the ratio is
bounded by $2$ for small $r$, so \eqref{eq:disk-trunc} and
H\"older allow replacement by $H+2at V$ there at cost $o(r^2)$.
In particular, writing $\operatorname{av}_{|t|=r}$ for normalized
angular average,
\begin{equation}\label{eq:disk-average}
 \operatorname{av}_{|t|=r}\|L_r(t)\|_{q,c_t}^q
 =1+4|a|^2 r^2\!
 \int \Big(\eta^2|V|^2-2\eta\operatorname{Re}(\varphi_{\bar c}V\overline H)
       +(|\varphi_c|^2-\varphi_{c\bar c})|H|^2\Big)
       |H|^{q-2}d\gamma_c+o(r^2).
\end{equation}
To justify the expansion, use the scalar estimate
\[
 \big||h+v|^q-|h|^q-q |h|^{q-2}\operatorname{Re}(v\bar h)\big|
 \le C_q |h|^{q-2}|v|^2\qquad (h\ne0).
\]
It follows by Taylor's theorem for $|v|\le |h|/2$ and directly
otherwise.  Thus the scalar second-order remainder divided by $r^2$
is dominated in the integral by a constant times
$|H|^{q-2}|V|^2$. More precisely, let $w_t=d\gamma_{c_t}/d\gamma_c$
and $J_t=|H+2at V|^q$. In the product $w_tJ_t$ subtract the
constant and linear terms. The remainder is the sum of
\[
 w_t(J_t-J_0-J'_0[t]),\quad (w_t-1)J'_0[t],\quad
 (w_t-1-w'_0[t])J_0 ,
\]
where primes denote real differentials in the complex parameter.
On the truncated ball $w_t\le2$. After division by $r^2$ the
last two terms are bounded respectively by a fixed polynomial in
$|y|$ times $|H|^{q-1}|V|$ and $|H|^q$, because the first two
derivatives of $w_t$ have polynomial bounds there. These are
integrable by the exponential moments. This proves domination
without requiring any extra moment of $|H|^{q-2}|V|^2$.
The omitted mass of $|H|^q$ beyond $R$ is $o(r^2)$.
Only the mixed coefficient survives averaging, and the derivative
of $c_t$ at zero is $2a$.

\begin{proof}[Proof of Proposition~\ref{prop:disk-bound}]
The numerator $t\mapsto\Lambda_{a+t}(L_r(t))$
is holomorphic near the closed disk of radius $r$ for sufficiently
small $r$.  This follows from the fixed polynomial truncation times
$M^{-1}$, since the real part of the exponent of $M((a+t)x)^{-1}$
at $t=0$ equals $-B|a|^4|x|^2/q$.  By \eqref{eq:disk-trunc},
$\log |\Lambda_a(H_N)|=\log U(a)+o(r^2)$. In particular
the numerator is nonzero at the center and its logarithmic
singularities on the circle are integrable. The sections are
nonzero for all $|t|\le r$ since in the \emph{fixed} fiber
$\|L_r(t)\|_{q,c}\ge\|H_N\|_{q,c}-2|a|r\|V_N\|_{q,c}=1-o(1)$.
Their moving norms are positive and continuous on the circle.
The pointwise bound of the numerator by
$U(a+t)\|L_r(t)\|_{q,c_t}$ thus bounds $\log U(a+t)$ from
below by an integrable function. The submean inequality
for the logarithm of the numerator and Jensen's inequality give
\[
 \operatorname{av}_{|t|=r}\log U(a+t)
 \ge \log U(a)+o(r^2)
       -\frac1q\log\!\left(
             \operatorname{av}_{|t|=r}\|L_r(t)\|_{q,c_t}^q\right).
\]
By \eqref{eq:disk-average} and \eqref{eq:disk-curvature}, the lower
limit of the mean increment divided by $r^2$ is nonnegative.
This proves subharmonicity.  Indeed, an upper semicontinuous
function with this property wherever it is finite satisfies
harmonic comparison.  Otherwise, after subtracting a harmonic
majorant of its boundary values on a closed disk, one can add a
sufficiently small positive multiple of the squared distance to
the center and still have a finite interior maximum exceeding
all boundary values.  At that maximum the mean increment before
the addition was at most a strictly negative multiple of $r^2$.

Finally suppose $f$ annihilates the polynomials of degree below $d$.
For small $|a|$, all unit vectors in $\mathcal F_{a^2}$ satisfy
$|H(z)|\le C e^{C|z|^2}$ with uniform $C$.  Thus
$b\mapsto\int f(x)H(bx)d\gamma(x)$ is uniformly bounded and
holomorphic on a fixed small disk around zero. Its first $d$
Taylor coefficients vanish by the moment assumption.  Hence
$U(a)=O(|a|^d)$ at zero.  The subharmonic function
$\log U(a)-d\log|a|$ on the punctured disk extends subharmonically
across zero by local boundedness above.  Apply the maximum
principle on circles $|a|=r$ and use $U\le\|f\|_p$, then
let $r\uparrow1$.  This yields \eqref{eq:disk-main}, with the
zero function case immediate.
\end{proof}
\section{The covariance derivative}\label{sec:curvature}

We prove \eqref{eq:disk-curvature}. Write
$\varphi_i=\partial_{z_i}\varphi$ and $H_i=\partial_{z_i}H$.
Use Wirtinger derivatives, so $\partial_{\bar z_j}\bar z_j=1$.
Direct differentiation gives
\begin{align}
 \varphi_i &=B(\bar z_i-\bar c z_i),&
 \varphi_{i\bar j}&=B\delta_{ij},\nonumber\\
 \varphi_c &=-\tfrac12\sum_i\varphi_i^2-\tfrac n2 B\bar c,&
 \varphi_{c\bar z_i}&=-B\varphi_i,\nonumber\\
 \varphi_{c\bar c}&=B\sum_i|\varphi_i|^2-\tfrac n2 B^2 .
 \label{eq:covder}
\end{align}
For the last identity use
$\partial_{\bar c}\varphi_i=-B\overline{\varphi_i}$.
Our goal is to approximate $\varphi_c H$ by an entire function
in the measure $|H|^{q-2}d\gamma_c$ with squared error at most
$\int\varphi_{c\bar c}|H|^q d\gamma_c$.
For the analogous weight in the point evaluation problem see
\cite[Theorem~1.2]{CX}. An estimate using just the lower bound on the complex
Hessian would miss the negative term $-nB^2/2$. We retain the
derivative term in the weighted integration by parts identity.

\subsection{Weighted derivatives}
For $\epsilon\in(0,1]$ put
\[
 d\mu_\epsilon=(|H|^2+\epsilon)^{\eta-1}d\gamma_c
               =e^{-\psi_\epsilon}d\lambda,\qquad
 \psi_\epsilon=\varphi+(1-\eta)\log(|H|^2+\epsilon).
\]
The sign of the extra term is the place where $q\le2$ enters.
Indeed
\[
 \partial_i\partial_{\bar z_j}\psi_\epsilon
 = B\delta_{ij}+(1-\eta)\frac{\epsilon H_i\overline{H_j}}
                                  {(|H|^2+\epsilon)^2},
\]
so the matrix dominates $B I$.
All norms and inner products with subscript $\epsilon$
use $\mu_\epsilon$, and inner products are linear in their first argument.
We will use
\begin{equation}\label{eq:H-derivative}
 \int\sum_i |H_i|^2 |H|^{q-2}d\gamma_c<\infty .
\end{equation}
Indeed,
\[
 \partial_i\partial_{\bar z_i} (|H|^2+\epsilon)^\eta
 =\eta (|H|^2+\epsilon)^{\eta-2}
                (\epsilon+\eta |H|^2)|H_i|^2
 \ge\eta^2 (|H|^2+\epsilon)^{\eta-1}|H_i|^2 .
\]
Multiply by $e^{-\varphi}$ times a smooth cutoff supported on
$|z|<2R$, equal to one on $|z|\le R$, $R\ge1$, and integrate
twice by parts. Derivatives of the cutoff of order one and two
are bounded independently of $R$ by dilation. The integrals on
the right are consequently bounded by a constant times
$\int (1+|z|^2)(1+|H|^q)d\gamma_c$. Let $R\to\infty$, then
$\epsilon\downarrow0$.

We take $\bar\partial$ on functions and forms in its maximal
weak domain, consisting of square integrable inputs whose
distributional derivative is square integrable in the same
weight. In this section only, write $D=\bar\partial$ on functions
and $L_\epsilon=D^*D$, with the adjoint in the indicated weight.
Put $A_i=\varphi_i H$. We have
\[
 D A_i=B H\,d\bar z_i,\qquad
 L_\epsilon A_i=B(A_i-\eta H_i-R_i),\qquad
 R_i=(1-\eta)\frac{\epsilon}{|H|^2+\epsilon}H_i .
\]
These identities follow by applying
$-\partial_i+\partial_i\psi_\epsilon$ to $BH$.
By \eqref{eq:H-derivative} and dominated convergence,
$\sum_i\|R_i\|_\epsilon^2=o(1)$ as $\epsilon\downarrow0$.
For $X_i=\tfrac12(A_i+\eta H_i)$ we therefore have
\begin{equation}\label{eq:X}
 (B+L_\epsilon)X_i=B A_i-\tfrac B2 R_i,\qquad
 \langle\eta H_i,A_i\rangle_\epsilon
       =\|A_i\|_\epsilon^2-B\|H\|_\epsilon^2+o(1).
\end{equation}
For the first identity use $D H_i=0$. For the second, test
the formula for $L_\epsilon A_i$ against $A_i$ and use
$\|DA_i\|_\epsilon^2=B^2\|H\|_\epsilon^2$.
The identities with $L_\epsilon$ hold weakly by integration
against compactly supported smooth functions. They extend to
all tests with square integrable weak $\bar\partial$ by
cutoff and local mollification. All terms have the needed
integrability by \eqref{eq:H-derivative} and the hypothesis on $H$.

\subsection{The projection estimate}

Let $D_1$ denote $\bar\partial$ on $(0,1)$-forms, with coefficients
indexed by increasing pairs for the output. For a compactly
supported smooth form $w=(w_i)$, the Morrey--Kohn--H\"ormander
identity \cite[Proposition~4.3.1]{CS} gives
\begin{align}
 \|D^*w\|_\epsilon^2+\|D_1 w\|_\epsilon^2
 &=\sum_i\|Dw_i\|_\epsilon^2+
 \int\sum_{i,j}(\partial_i\partial_{\bar z_j}\psi_\epsilon)
                       w_i\bar w_j\,d\mu_\epsilon\nonumber\\
 &\ge \sum_i(\|Dw_i\|_\epsilon^2+B\|w_i\|_\epsilon^2)
       =:\mathcal B(w).
 \label{eq:boch}
\end{align}
This follows by expanding both squares and commuting
$\partial_{\bar z_j}$ past $-\partial_i+\partial_i\psi_\epsilon$.
The inequality extends to the joint domain of $D^*$ and $D_1$.
Indeed, multiplying by cutoffs on balls of increasing radii adds
only terms bounded by the gradient of the cutoff times $|w|$.
On compact sets, mollification approximates in both graph norms
because the first-order coefficients are constant and the
zeroth-order coefficients are smooth. Applying the inequality
to differences of approximants proves convergence of their
componentwise weak derivatives in $L^2(\mu_\epsilon)$ as well.

Let $G=\varphi_c H$ and let $u$ be its residual after orthogonal
projection onto the entire functions in $L^2(\mu_\epsilon)$, that is,
$u=G-P_\epsilon G$ where $P_\epsilon$ is the holomorphic projection.
We have $Du=-B A$. For forms $w$ in the joint domain with $D_1w=0$,
\eqref{eq:X} and Cauchy--Schwarz for the form $\mathcal B$ give
\[
 |\langle u,D^*w\rangle_\epsilon|
 =|B\langle A,w\rangle_\epsilon|
 \le \big(\mathcal B(X)^{1/2}+o(1)\big)\mathcal B(w)^{1/2}
 \le \big(\mathcal B(X)^{1/2}+o(1)\big)\|D^*w\|_\epsilon.
\]
In detail, for the sesquilinear form associated to $\mathcal B$,
\[
 B\langle A,w\rangle_\epsilon
    =\mathcal B(X,w)+\tfrac B2\langle R,w\rangle_\epsilon .
\]
Here $o(1)$ is uniform in $w$ since $\mathcal B(w)\ge B\|w\|_\epsilon^2$.
The vectors $D^*w$ for these closed forms are dense in
$(\ker D)^\perp$. Indeed, projecting any element of the domain
of $D^*$ onto $\ker D_1$ does not change its image under $D^*$,
since $\operatorname{ran}D\subset\ker D_1$ implies
$(\ker D_1)^\perp\subseteq\ker D^*$. Now use
$\overline{\operatorname{ran}D^*}=(\ker D)^\perp$ for the closed
densely defined weak derivative. The kernel consists of entire
functions up to null sets by the distributional Cauchy--Riemann
equations. Thus \eqref{eq:X} gives
\begin{align*}
 \|u\|_\epsilon^2
 &\le \mathcal B(X)+o(1)
 =B\operatorname{Re}\sum_i\langle A_i,X_i\rangle_\epsilon+o(1)\\
 &= B\sum_i\|A_i\|_\epsilon^2-\tfrac n2 B^2\|H\|_\epsilon^2+o(1)
 =\int\varphi_{c\bar c}|H|^2d\mu_\epsilon+o(1).
\end{align*}
Since $\|P_\epsilon G\|_\epsilon\le\|G\|_\epsilon=O(1)$ and
$\mu_\epsilon$ dominates a positive constant times Lebesgue measure
on each compact set, a subsequence of $P_\epsilon G$ converges
locally uniformly to an entire function $\eta V$.
Fatou's lemma for the left side, and dominated convergence for the
right, yield
\[
 \int|\varphi_cH-\eta V|^2 |H|^{q-2}d\gamma_c
       \le \int\varphi_{c\bar c}|H|^q d\gamma_c.
\]
This is \eqref{eq:disk-curvature}.

\section{The derivative at the real Gaussian boundary}\label{sec:boundary}

Let $f$ be a real Gaussian $d$-tail polynomial normalized by
$\|f\|_p=1$. Put $h=|f|^{p-2}f$. For $0<a<1$, set
$\sigma=\sqrt{1-a^2}/a$ and take independent $X\sim\gamma$ and
$W\sim\gamma_0$ as before. Define the nonnegative scalar remainder
\[
 \mathcal R(u,v)=|u+v|^q-|u|^q-q\operatorname{Re}(|u|^{q-2}\bar u v).
\]
We use zero for $|u|^{q-2}\bar u$ at zero.
For any $H\in\mathcal F_{a^2}$, write $Y=H(a(X+\sigma W))$.
Since $|h|^{q-2}h=f$, the conditional mean identity and
\eqref{eq:disk-main} imply
\begin{align}
 \mathbb E\mathcal R(h(X),Y-h(X))
 &=\mathbb E|Y|^q+q-1-q\operatorname{Re}\Lambda_a(H)\nonumber\\
 &\ge(q-1)(1-a^{pd}).
 \label{eq:lower}
\end{align}
The last step minimizes $r^q-qa^dr$ over $r\ge0$.

\subsection{Testing with a holomorphic approximation}
The extension we need is provided by ordinary convolution at a
scale proportional to $\sigma$. Take a fixed $K>2$ and put
\[
 H(az)=(2\pi K^2\sigma^2)^{-n/2}
 \int_{\mathbb R^n}h(y)
       \exp\!\left(-\frac{(z-y)\cdot(z-y)}{2K^2\sigma^2}\right)dy.
\]
This is entire by polynomial growth of $h$. Write
$\rho=\min(2,p-1)$. For some $C,M$ depending on $f,p$,
\[
 |h(y)-h(x)-\nabla h(x)\cdot(y-x)|
 \le C(1+|x|+|y|)^M |y-x|^\rho .
\]
Indeed $\nabla h=(p-1)|f|^{p-2}\nabla f$ is locally
$(\rho-1)$-H\"older with polynomial bounds by the scalar power
inequality. Convolution reproduces the affine part by analytic
continuation. The modulus of the complex kernel at $z=X+\sigma W$
is a real Gaussian kernel centered at $X+\sigma\operatorname{Re}W$
times $\exp(|\operatorname{Im}W|^2/(2K^2))$. Applying the remainder
bound under this kernel yields
\begin{equation}\label{eq:expY}
 Y=h(X)+\sigma L+R,\qquad L=\nabla h(X)\cdot W,\qquad
 \|R\|_q\le C'\sigma^\rho,\quad 0<\sigma\le1 .
\end{equation}
Explicitly, under the absolute kernel use
$y=X+\sigma\Re W+K\sigma U$ with $U$ standard real Gaussian.
Taking the expectation in $U$ gives
\[
 |R|\le C\sigma^\rho(1+|X|+|W|)^{M'}
            \exp(|\Im W|^2/(2K^2)).
\]
The exponential factor has finite $q$th moment even after any
polynomial multiplier. This verifies membership in $\mathcal F_{a^2}$.
In particular $\rho q>2$.

For the leading perturbation only, dominated convergence gives
\begin{equation}\label{eq:boundary}
 \lim_{\sigma\downarrow0}\frac{\mathbb E\mathcal R(h(X),\sigma L)}{\sigma^2}
   =\frac{q^2}{4}\int |h|^{q-2}|\nabla h|^2d\gamma
   =\frac{p^2}{4}\int |f|^{p-2}|\nabla f|^2d\gamma .
\end{equation}
Indeed the zero set of the nonzero polynomial $f$ is null,
and the scalar remainder bound
used in Section~\ref{sec:disknorm} dominates the quotient by
$C_q|h|^{q-2}|L|^2$, which is integrable by the last identity.
The conditional law of $L$ is circular with second moment
$|\nabla h(X)|^2$. In the second-order Taylor expansion only the
mixed term $\partial_u\partial_{\bar u}|u|^q=(q^2/4)|u|^{q-2}$
survives the angular average.

To include $R$, fix $0<\delta<1$ and use convexity in the second
variable together with $\mathcal R(u,v)\le C_q|v|^q$, which follows
by integrating the $(q-1)$-H\"older gradient. Thus
\[
 \mathbb E\mathcal R(h(X),\sigma L+R)
 \le (1-\delta)\mathbb E\mathcal R(h(X),\sigma L/(1-\delta))
      +C_q\delta^{1-q}\|R\|_q^q .
\]
Divide by $\sigma^2$, take a limit superior, and then let
$\delta\downarrow0$. The first term gives the right side of
\eqref{eq:boundary} divided by $1-\delta$ and the second tends
to zero for fixed $\delta$ since $\rho q>2$. Thus the right
side of \eqref{eq:boundary} bounds the full limit superior.
Since $a=(1+\sigma^2)^{-1/2}$, \eqref{eq:lower} yields
\[
 \frac{(q-1)pd}{2}\le
          \frac{p^2}{4}\int |f|^{p-2}|\nabla f|^2d\gamma .
\]
Consequently Gaussian integration by parts gives
\begin{equation}\label{eq:sharpgauss}
 \int |f|^{p-2}f\,\mathcal N f\,d\gamma
 =(p-1)\int |f|^{p-2}|\nabla f|^2d\gamma
 \ \ge\ \frac{2d}{p}\int |f|^p\,d\gamma ,
\end{equation}
where homogeneity removes the normalization.

\subsection{The full tail space}
Let $P_t=\exp(-t\mathcal N)$ be the Ornstein--Uhlenbeck semigroup.
For polynomial $d$-tails, differentiating $\|P_t f\|_p^p$ and applying
\eqref{eq:sharpgauss} to $P_t f$ proves
$\|P_t f\|_p\le e^{-2td/p}\|f\|_p$.
Polynomials are dense in $L^p(\gamma)$, since an annihilating dual
function times $\gamma$ would have identically zero entire Laplace
transform. Subtracting the finitely many Hermite levels below $d$
is continuous in $L^p$ for fixed $n,d$ by H\"older. Thus polynomial
tails are dense in the full tail, and contractivity gives the
assertion by passage to the limit.
For real Hilbert space values, apply the scalar estimate to random
Gaussian linear functionals on any finite-dimensional projection
of the range and integrate the $p$th powers. The identity
$\mathbb E|\langle G,v\rangle|^p=\mathbb E|G_1|^p\|v\|^p$ gives the
same constant. Approximation by finite-dimensional projections
suffices for general Bochner $L^p$ functions, whose essential range
is contained in a separable subspace. Realification covers complex
Hilbert spaces. Finally, on the domain of the positive generator,
$\mathcal N f$ is a tail whenever $f$ is, by taking difference
quotients. Integrating $P_t\mathcal N f$ from zero to infinity gives
$\|\mathcal N f\|_p\ge(2d/p)\|f\|_p$.

\subsection{An upper bound from the Gaussian line}\label{sec:gsharp}
Cortooms \cite[Section~7, proof of Theorem~5]{C} obtained the upper
bound $2/p$ for the Gaussian heat coefficient on the way to his
cube bound. We give a dual proof using his shifted exponential
and then transfer the obstruction to the generator. Fix $p>2$,
$A>\sqrt{2q}$ and $\mu=A\sqrt d$. On the Gaussian line set
\[
 u_\mu(x)=\exp\big(\mu x/p-\mu^2/(2p)\big).
\]
Then $u_\mu^p\,d\gamma$ is the law of a standard Gaussian shifted
by $\mu$. We show that $u_\mu$ is within $o(1)$ in $L^p(\gamma)$
of the $d$-tail as $d\to\infty$.

The localization we need is a Gaussian case of the restricted-range
inequality \cite[(3.5) and Theorem~6.3]{Lub}. We include a direct
proof. Fix $\sqrt{2q}<A_0<A_1<A$. For every nonzero polynomial
$Q$ of degree $<d$ set $v(x)=Q(x)e^{-x^2/(2q)}$ and normalize
$\|v\|_{L^q(dx)}=1$. These functions span the first
$d$ eigenfunctions of the oscillator
$-\partial_{xx}+x^2/q^2$. Indeed conjugation by the exponential
gives $-\partial_{xx}+(2x/q)\partial_x+1/q$ on polynomials.
By symmetry and triangularity the orthonormal basis $v_j$ obtained
by orthogonalizing the powers times the exponential has eigenvalues
$(2j+1)/q$, $0\le j<d$. Consequently
\[
 \|v'\|_2\le\sqrt{2d/q}\,\|v\|_2,\qquad
 \|v\|_\infty^2\le 2\|v'\|_2\|v\|_2
\]
in Lebesgue norms. Combining these with
$\|v\|_2^2\le\|v\|_\infty^{2-q}\|v\|_q^q$ gives a polynomial
bound in $d$ for $\|v\|_2$.

For $x\ge A_0\sqrt d$ the potential
$x^2/q^2-(2j+1)/q$ is at least $\kappa^2 d$ for some $\kappa>0$
independent of $j<d$. Comparison in the eigenfunction equation
gives
\[
 |v_j(x)|\le C d^{1/4}
       \exp\big(-\kappa\sqrt d\,(x-A_0\sqrt d)\big).
\]
Indeed the right side dominates both signs at the left endpoint
by the preceding supremum estimate, is a supersolution, and all
functions tend to zero at infinity. A positive interior maximum
of the difference is impossible. Expanding $v$ in the $v_j$
therefore shows that its $L^q(dx)$ mass on $x\ge A_1\sqrt d$
is exponentially small, uniformly in $Q$. The $L^q(\gamma)$
mass of $Q$ is proportional to that of $v$ on every set.
On the complementary half-line the $L^p(\gamma)$ mass of $u_\mu$
is exponentially small. H\"older on both regions gives
$\int u_\mu Q\,d\gamma=o(1)\|Q\|_{L^q(\gamma)}$ uniformly.
Duality with the span of the first $d$ Hermite polynomials proves the claim.

If $c$ is a uniform heat coefficient, at $t=1/d$ contractivity,
the approximation just proved and Mehler's formula give
\[
 \exp\left(-\frac{(p-1)\mu^2}{2p^2}(1-e^{-2/d})\right)
       =\|P_{1/d}u_\mu\|_p\le e^{-c}+o(1).
\]
Let $d\to\infty$ then $A\downarrow\sqrt{2q}$ to obtain $c\le2/p$.

For a real unit vector $u$ in the generator domain write
$D_p(u)=\int |u|^{p-2}u\,\mathcal Nu\,d\gamma$.
The heat estimate already proved implies $D_p(u)\ge0$ on tails
by differentiation.

A uniform generator estimate implies the same heat estimate by
taking tensor products. Fix such a unit vector $u$ in the
$d$-tail. Then $u^{\otimes M}$ is an $Md$-tail because every monomial
of lower degree has degree below $d$ in some block. The semigroup
factors, so differentiation in $L^p$ gives a sum with
$\mathcal Nu$ in one factor at a time. Wherever the product
is nonzero,
\[
 \frac{\mathcal N(u^{\otimes M})}{M u^{\otimes M}}
   =\frac{1}{M}\sum_{i=1}^M\frac{\mathcal Nu(x_i)}{u(x_i)}.
\]
Under the product law with marginal $|u|^p\,d\gamma$, each
summand has finite $p$th moment and mean $D_p(u)$. The average
converges to this mean in $L^p$, by truncation and the law of
large numbers. On the zero set of the product, at most one term
in its generator can be nonzero. This contributes at most
$M^{1-p}\|\mathcal Nu\|_p^p$ to
$\|\mathcal N(u^{\otimes M})/M\|_p^p$.
Thus a uniform generator coefficient $c$ forces $cd\le D_p(u)$
on all real polynomial $d$-tails of unit $L^p$-norm. By homogeneity,
\[
 \int |u|^{p-2}u\,\mathcal Nu\,d\gamma\ge cd\|u\|_p^p
\]
for every real polynomial $d$-tail $u$. Integration along the heat
flow, followed by density, gives the heat estimate with that
coefficient, so $c\le 2/p$.

\section{Why \texorpdfstring{$K$}{K}-convexity does not suffice}\label{sec:kconvex}
In this section we allow the outer exponent $p$ to range over
$(1,\infty)$. For a Banach space $X$ let $K(X)$ be the supremum over all
finite cubes of the norm of the first Walsh projection on
$L^2(\{-1,1\}^n;X)$. Finiteness of $K(X)$ is $K$-convexity.
Here $\chi_S(x)=\prod_{j\in S}x_j$ are the Walsh characters.
By Pisier's theorem \cite{Pis}, $K$-convexity is equivalent to
nontrivial Rademacher type. For such targets Mendel and Naor
\cite[Theorems~5.1 and~5.10]{MN} obtained a cube generator
bound of order $d^\delta$ for some $\delta=\delta(p,K(X))>0$.
See also \cite[Theorem~6]{EIC} for the semigroup estimate and
\cite{Vol} for another proof of a generator bound.

\begin{theorem}\label{thm:negative}
Fix $1<p<\infty$ and $1<r<2$. For the single target
$X=\ell^r$, in Gaussian space with $A=\mathcal N$ and on the
cube with $A=D$, there are $X$-valued $d$-tails with arbitrarily
large $d$ and
\[
 \frac{\|AF\|_{L^p(X)}}{d\|F\|_{L^p(X)}}\longrightarrow0.
\]
For any $0<U<\infty$ one can arrange
\[
 \sup_{0\le u\le U}
 \frac{\|e^{-u A/d}F-F\|_{L^p(X)}}{\|F\|_{L^p(X)}}\longrightarrow0 .
\]
In particular no constants $C<\infty$, $c>0$ give decay
$C e^{-cdt}$ on all these tails. Such examples exist with
$K(X)$ arbitrarily close to one.
\end{theorem}
\begin{proof}
By \cite[Theorems 1.1 and 1.2]{HI} there are real scalar
$d$-tails $f$ with $\|Af\|_r/(d\|f\|_r)$ arbitrarily small.
In Gaussian space these can be taken to be polynomials.
On $M$ independent blocks put
\[
 F_M(x_1,\ldots,x_M)=M^{-1/r}
             (f(x_1),\ldots,f(x_M),0,\ldots).
\]
Every coordinate remains in the $d$-tail on the product, and
$A F_M$ has the same form with $Af$ in place of $f$. For
$g\in\{f,Af\}$ put $S_M=M^{-1}\sum_{j=1}^M |g(x_j)|^r$.
By the strong law of large numbers, $S_M\to\mathbb E|g|^r$ almost
surely. Since $2p/r>1$, Jensen's inequality gives
\[
 \sup_{M\ge1}\mathbb E S_M^{2p/r}\le\mathbb E|g|^{2p}<\infty.
\]
Thus the random variables $S_M^{p/r}$ are uniformly integrable, so
$\mathbb E S_M^{p/r}\to(\mathbb E|g|^r)^{p/r}$ even when $p<r$.
Taking $p$th roots gives
\[
 \|F_M\|_{L^p(\ell^r)}\longrightarrow\|f\|_r,\qquad
 \|AF_M\|_{L^p(\ell^r)}\longrightarrow\|Af\|_r .
\]
Choose $M$ after $f$. The heat assertion follows from
$\|(I-e^{-tA})F_M\|_{L^p(X)}\le t\|AF_M\|_{L^p(X)}$ by
contractivity. For a proposed prefactor $C$, choose $U$ with
$C e^{-cU}<1$.

For completeness, let $s=r/(r-1)$, and let $B_s$ be the scalar
upper Khintchine constant at exponent $s$ (see \cite{Haa} for its
exact value). For a real scalar $g$
on the cube, duality gives
$(\sum_i|\widehat g(\{i\})|^2)^{1/2}\le B_s\|g\|_r$.
Minkowski's inequality followed by this bound on each coordinate
of $G=(g_j)_j$ gives
\[
 \|\operatorname{Rad}G\|_{L^2(\ell^r)}
 \le \left(\sum_j\Big(\sum_i|\widehat g_j(\{i\})|^2\Big)^{r/2}
       \right)^{1/r}
 \le B_s\|G\|_{L^r(\ell^r)}
 \le B_s\|G\|_{L^2(\ell^r)} .
\]
Here $\operatorname{Rad}$ is the first Walsh projection.
The scalar bound is finite by the subgaussian moment generating
function estimate $\prod_i\cosh(ta_i)\le e^{t^2\|a\|_2^2/2}$.
For $2\le s\le4$, interpolation of the second and fourth
moments gives $B_s\le3^{1/2-1/s}$, which tends to one as
$r\uparrow2$. This proves the last assertion for real targets,
which already suffice. For complex targets use the real isometric embedding
$z\mapsto \Re(e^{i\theta}z)/\|\cos\theta\|_r$ into real
$L^r$ of the circle and integrate in place of summation.
\end{proof}

The argument also excludes any target containing the spaces
$\ell^r_M$ with uniformly bounded distortion for a fixed $1<r<2$.
Indeed applying the corresponding linear embeddings multiplies
the generator ratio by at most that distortion. By the
Maurey--Pisier theorem \cite[Remark~2.8, Theorem~2.3]{MP}, this
applies to every infinite-dimensional $K$-convex space whose
supremum of Rademacher types is strictly below two.

On the cube, Theorem~\ref{thm:negative} answers the linear generator
question in \cite[Remark~5.12, (152)]{MN} negatively for every
$1<p<\infty$. It also rules out a uniform heat bound of the form
$Ce^{-cdt}$. The strict contraction conjecture in
\cite[Remark~5.3, (98)]{MN} asks whether, for each $K$-convex target
$X$ and fixed $d\ge1$, $1<p<\infty$ and $t>0$, the supremum over
dimensions of the norm of $P_t$ on the $L^p(X)$ $d$-tail is strictly
less than one. Our examples have $d\to\infty$ and $t=u/d$, so they
do not settle that question. The scalar cube problem
for $p>2$ is separate.

\section{A comparison for scalar cube tails}\label{sec:cube}
For the rest of the paper we return to real-valued functions and
$2<p<\infty$.
Write $M_s(u)=\operatorname{sgn}(u)|u|^s$ on the real line.
Partition the coordinates into $B$ blocks of sizes $n_i$.
Let $\mathsf S f$ be the average of $f$ under permutations within
the blocks. For $H=M_{p/2}(f)$ put
$m_i=\sum_{j\text{ in block }i}\|D_j H\|_2^2$.

\begin{theorem}\label{thm:blocks}
For every real $d$-tail $f$ and every such partition,
\begin{equation}\label{eq:blockmain}
 \|\mathsf S f\|_p^p \le C_p
 \sum_i\left(\frac1d+\frac1{\sqrt{d n_i}}\right)m_i .
\end{equation}
If $f$ is invariant under permutations within each block and
$n_i\ge d$ for all $i$, then $\|P_t f\|_p\le e^{-c_pdt}\|f\|_p$
regardless of the number of blocks. For invariant functions with
arbitrary block sizes the rate is at least $c'_p d/\sqrt B$.
\end{theorem}

Indeed the signed Stroock--Varopoulos inequality
\cite[Lemma~2.4]{HMO}, obtained by Cauchy--Schwarz on each edge, gives
$\mathbb E[M_{p-1}(f)Df]\ge 4(p-1)\sum_i m_i/p^2$.
For arbitrary sizes fix the signs in blocks of size less than
$d/(2B)$. Fewer than $d/2$ signs are fixed, so the remaining
tail starts at least at $\lceil d/2\rceil$. Apply
\eqref{eq:blockmain} there and average over the fixed signs.
The assertions follow by differentiation along the heat flow,
which preserves the symmetries, and give the corresponding generator
bounds as well.

For a single block this answers the symmetric Bernstein question
in \cite[final section]{Icube} for $p>2$. Indeed, if $g$ is symmetric
of degree $\le(1-\theta)n$ with $0<\theta\le1$, then
$f=\chi_{\{1,\ldots,n\}}g$ is a symmetric $\lceil\theta n\rceil$-tail.
Thus $\|(n-D)g\|_p=\|Df\|_p\ge c_p\theta n\|g\|_p$.
The splitting inequality $\|Dg\|_p^p+\|(n-D)g\|_p^p\le n^p\|g\|_p^p$
of \cite[Lemma~B and Corollary~D]{Icube} gives
$\|Dg\|_p\le (1-c_{p,\theta})n\|g\|_p$.

We encode the number of positive signs in each block by a Gaussian
quantile. The first two lemmas show that very little mass can pass
from a Walsh tail to low Hermite levels. For the reverse estimate
on heat increments we couple different counts using one random
ordering per block. This allows $f$ in \eqref{eq:blockmain} to be
arbitrary.

\subsection{Interpolating the binomial quantiles}
In a single block of size $n$, put
$w_j=2^{-n}\binom nj$, $F_j=\sum_{l\le j}w_l$,
$X_j=\Phi^{-1}(F_j)$, with $\Phi,\phi$ the standard normal
distribution function and density. Set $X_{-1}=-\infty$,
$X_n=\infty$. Let $U$ send $v_j$ to the step function with value
$v_j$ on $(X_{j-1},X_j]$, and $S=U^*$ average on these intervals
with conditional Gaussian measure. We identify functions of $j$
with symmetric cube functions by counting positive signs. The operator $D$ on this subspace has
eigenspaces given by the orthogonal polynomials in $j$, since
the sums of characters at each level are the successive coefficients
of $(1+t)^j(1-t)^{n-j}$.

The $X_j$ are the binomial--normal cutpoints studied by Carter and
Pollard \cite[Sections~1--2]{CP}. For the corresponding real incomplete
beta asymptotics see Temme \cite[Section~3]{Temme}. We need estimates
on a complex disk to approximate by Taylor polynomials.

\begin{lemma}\label{lem:quant}
There are absolute $c,C>0$ such that for all sufficiently large
$n$ the quantiles admit a holomorphic interpolation $X(z)$
on $|z-n/2|<cn$ satisfying
\[
 |X(z)|\le C(1+|z-n/2|)/\sqrt n,\qquad
 |X'(z)|\le C/\sqrt n,\qquad
 |\phi(X(z))|\le C\sqrt n\,|w(z)|,
\]
where $w(z)=2^{-n}\Gamma(n+1)/(\Gamma(z+1)\Gamma(n-z+1))$.
\end{lemma}
\begin{proof}
Put $N=n-1$, $a=(2z-N)/N$ and
$L(s,a)=\tfrac12(1+a)\log(1+s)+\tfrac12(1-a)\log(1-s)$.
The ratio
\[
 F(z)=\frac{\int_0^1 e^{N L(s,a)}\,ds}
            {\int_{-1}^1 e^{N L(s,a)}\,ds}
\]
equals $F_j$ at central integers $z=j$. Indeed differentiate
$\sum_{l\le j}\binom nl t^l(1-t)^{n-l}$ and integrate from
$1/2$ to $1$, then substitute $s=2t-1$. The denominator $I$
is $2^n\Gamma(z+1)\Gamma(n-z)/\Gamma(n+1)$, so
$w(z)=1/((n-z)I)$.

Near $(s,a)=(0,0)$ define $u^2=2(L(a,a)-L(s,a))$ with
$u=(a-s)(1+O(|s|+|a|))$. The square root is holomorphic since
$L_s=(a-s)/(1-s^2)$. Write $s=s(u,a)$ for the local inverse,
$J=-s_u$, $b=u(0,a)$ and $W=\sqrt N\,b$. Thus $b^2=2L(a,a)$.
We claim, uniformly on a fixed sufficiently small disk $|a|<a_0$,
\[
 F(z)=\Phi(W)+O(N^{-1/2}|e^{-W^2/2}|),\qquad
 |I|\lesssim N^{-1/2}|e^{NL(a,a)}|.
\]
Fix $r>0$ small inside the chart, then take $a_0$ small enough.
After division by $e^{NL(a,a)}$ the denominator and numerator equal,
up to $O(e^{-c_0N})$,
\[
 \int_{-r}^r e^{-Nu^2/2}J(u,a)\,du,\qquad
 \int_{-r}^b e^{-Nu^2/2}J(u,a)\,du
\]
respectively. Indeed cut the original intervals at $s(\pm r,0)$.
On the discarded real tails $\Re L(s,a)=L(s,\Re a)\le-c_1<0$
by monotonicity, while $|L(a,a)|$ is small. The transformed
endpoints differ from $\pm r$ by $O(a_0)$ and can be joined to
them inside $\Re(u^2)>r^2/2$. All other paths lie in the chart.

Set $C_N=\sqrt{N/(2\pi)}e^{-NL(a,a)}I=J(0,a)+O(N^{-1})$
by Taylor expansion on the symmetric interval, so it is bounded
away from zero. Subtract $C_N$ from $J$ in the numerator.
The resulting integral on $[-r,r]$ is exponentially small.
We may thus integrate from $-r$ to $b$ if $\Re b\le0$, or from
$r$ to $b$ otherwise, up to this error. Write
$J-C_N=u J_1(u,a)+O(N^{-1})$ with constant remainder and $J_1$
and its first derivative uniformly bounded. Use a horizontal path
at height $\Im b$ with a short endpoint segment at $\pm r$.
On its horizontal part $|e^{-Nu^2/2}|\le|e^{-Nb^2/2}|$.
Integration by parts on $uJ_1$ bounds the resulting integral by
$C N^{-1}|e^{-Nb^2/2}|$. Absorb the exponential errors by
decreasing $a_0$. The constant term $C_N$ contributes $\Phi(W)$
after division by the denominator, up to an exponentially small
error from the Gaussian tail. This proves the claim.

On $|v|=K/\sqrt N$ one has
$\Phi(W+v)-\Phi(W)=\phi(W)v(1+O(|Wv|+|v|^2))$
if $|Wv|$ is small. Choose $K$ large, then shrink $a_0$,
so Rouch\'e's theorem gives a unique solution
$X=W+O(N^{-1/2})$ of $\Phi(X)=F(z)$ in this disk.
It is holomorphic by the implicit function theorem, and real for
real $z$ by uniqueness. The size bound follows from $b=O(a)$
and the derivative bound by Cauchy on a smaller disk. Finally
$|\phi(X)|\lesssim |e^{-NL(a,a)}|\lesssim\sqrt n |w(z)|$.
\end{proof}
\subsection{A bound for the Hermite coefficients of a step function}
\begin{lemma}\label{lem:quanttail}
For suitable absolute $t,s>0$ one has
$\|e^{tD} S e^{-s\mathcal N}\|_{2\to2}\le1$
uniformly over all block sizes.
\end{lemma}
\begin{proof}
Let $h_k=\mathrm{He}_k/\sqrt{k!}$ denote the orthonormal Hermites.
For every $\epsilon>0$, on a fixed smaller disk $|z-n/2|<cn$,
$Sh_k$ admits a holomorphic interpolation satisfying
\[
           |Sh_k(z)|\le C_\epsilon^{k+1}
                     e^{\epsilon |z-n/2|^2/n}.
\]
Indeed integrate $h_k\phi$ on the segment from $X(z-1)$ to
$X(z)$ and divide by $w(z)$. Its length is $O(1/\sqrt n)$
and $|\phi|\le C\sqrt n|w(z)|$ there since $|X(z)|\,|X(z)-X(z-1)|\le C$ by Lemma~\ref{lem:quant}.
Use $|h_k(u)|\le C_\delta^{k+1}e^{\delta|u|^2}$ for arbitrarily
small $\delta>0$, from Cauchy's formula at radius $\sqrt k$ in
the Hermite generating function when $k\ge1$.

For Walsh projection $\Pi_{\ge l}$ we claim
$\|\Pi_{\ge l}Sh_k\|_2\le C^{k+1} e^{-c' l}$.
It suffices to consider $1\le l\le c'' n$ with small fixed $c''$,
by monotonicity up to $l=n$ and adjusting constants for bounded $n$.
Take $R=A\sqrt{nl}$ with $A$ large and $c''$ small enough for
the analytic estimate. The Taylor polynomial of degree $l-1$
at $n/2$ is a Walsh polynomial of degree below $l$.
On $|j-n/2|\le R/2$ its error is at most
$2C_\epsilon^{k+1} e^{\epsilon A^2l}2^{-l}$.
Outside, the polynomial is bounded by
$C_\epsilon^{k+1} e^{\epsilon A^2l}l(1+(|j-n/2|/R)^l)$.
The binomial tail bound $\Pr(|j-n/2|>u)\le2e^{-2u^2/n}$
gives $\|j-n/2\|_{2l}\le C\sqrt{nl}$.
Also $\|Sh_k\|_4\le\|h_k\|_4\le C^{k+1}$ by the Hermite estimate.
Taking $A$ large and then $\epsilon$ small proves the claim in $L^2$.

Thus $\|e^{tD}Sh_k\|_2\le C_1^{k+1}$ for small $t>0$.
Constants are preserved and centered inputs have centered outputs.
On the centered subspace choose $s$ so large that
$\sum_{k\ge1}e^{-2sk} C_1^{2k+2}\le1$ and use Cauchy--Schwarz.
\end{proof}

\subsection{The transfer}
\begin{proof}[Proof of Theorem~\ref{thm:blocks}]
First we smooth the step function, independently of the estimate
for its Hermite coefficients. In a block of size $n$ fix $0<\eta\le1$
and write $\mathcal E(v)=\langle v,Dv\rangle$. Define $Tv$ by smoothing each jump of $Uv$
in the uniform coordinate $u=\Phi(x)$. On
$[F_j-r_j,F_j+r_j]$, $r_j=\eta\min(w_j,w_{j+1})/4$,
interpolate linearly from $v_j$ to $v_{j+1}$, leaving the rest
unchanged. The intervals are disjoint and Jensen gives
$\|Tv\|_2\le\|v\|_2$. The operator $U^*T$ is self-adjoint and
\[
 \langle v,(I-U^*T)v\rangle
 =\tfrac14\sum_{j=0}^{n-1}r_j |v_j-v_{j+1}|^2
 \le C\eta\mathcal E(v)/n ,
\]
since $\mathcal E(v)=\tfrac12\sum (n-j)w_j |v_{j+1}-v_j|^2$.
The equality also gives positivity of $U^*T$ since
$r_j\le\min(w_j,w_{j+1})/4$.
Moreover $\|(Tv)'\|_2^2\le C\mathcal E(v)/\eta$.
Indeed $\phi(\Phi^{-1}(u))\le C\sqrt n\,r_j/\eta$ on each transition
interval. For $|j-n/2|\le cn/2$ this follows from
Lemma~\ref{lem:quant} and comparability of neighboring masses,
since $\Phi^{-1}(u)$ lies between $X_{j-1}$ and $X_{j+1}$,
an interval of length $O(1/\sqrt n)$. Outside this range,
$\min(u,1-u)\le C r_j/\eta$ by summing geometric binomial ratios,
and $|\Phi^{-1}(u)|\le C\sqrt n$ since
$\min(u,1-u)\ge 2^{-n-1}$. Use
$\phi(x)\le C(1+|x|)\Phi(-|x|)$ by integration over
an interval of length $1/(1+|x|)$. Bounded $n$ only change the
constant. Integrating the square of
$(v_{j+1}-v_j)\phi(x)/(2r_j)$ proves the derivative estimate.
Now take products over the blocks, using
$\eta_i=\min(1,\sqrt{n_i/d})$. Write $U,S,T$ for the product
operators. For any function $v$ of the counts, let
$\mathcal E_i(v)$ denote the energy in block $i$.
We have
\[
 \|Uv-Tv\|_2^2\le 2\langle v,(I-U^*T)v\rangle
    \le C\sum_i\eta_i\mathcal E_i(v)/n_i,\qquad
 \|\nabla Tv\|_2^2\le C\sum_i\mathcal E_i(v)/\eta_i.
\]
Use $I-\prod_i A_i\le\sum_i(I-A_i)$ for commuting positive
contractions on distinct factors in the first estimate and
contractivity in the other variables in the second.
For a stationary Gaussian pair $(X,X')$ at time $1/d$, the
Hermite expansion bounds $\mathbb E|Tv(X)-Tv(X')|^2$ by
$2\|\nabla Tv\|_2^2/d$. Thus
\[
 \mathbb E|Uv(X)-Uv(X')|^2
    \le C\sum_i (d^{-1}+(d n_i)^{-1/2})\mathcal E_i(v).
\]

Independently for each block $i$, choose a uniformly random
ordering $\pi_i$ of the coordinates within that block.
Let $R_\pi f(j_1,\ldots,j_B)$ be $f$ evaluated with the first
$j_i$ signs of each ordering positive and all others negative.
Then $\mathbb E_\pi R_\pi f=\mathsf S f$ as functions of the counts,
and $\mathbb E_\pi\mathcal E_i(R_\pi H)=m_i$. Indeed the two
successive sets of sizes $j$ and $j+1$ form a uniform ascending
edge between these slices, and the other blocks are uniform
after averaging over their binomial counts. Apply the last display
to $v=R_\pi H$. With $G=U\mathsf S f$, Jensen and
$|M_{2/p}(a)-M_{2/p}(b)|^p\le 2^{p-2}|a-b|^2$ give
\[
 \|(I-P_{1/d})G\|_p^p\le\mathbb E|G(X)-G(X')|^p
 \le C_p\sum_i(d^{-1}+(d n_i)^{-1/2})m_i.
\]

It remains to bound the left side below by $c_p\|G\|_p^p$.
Lemma~\ref{lem:quanttail} tensorizes on $L^2$. Taking adjoints
and using that $\mathsf S$ preserves the tail,
\[
 \|e^{-s\mathcal N}G\|_2\le\|e^{-tD}\mathsf S f\|_2
 \le e^{-td}\|\mathsf S f\|_2\le e^{-td}\|G\|_p .
\]
The Hermite projection of $G$ below $k=\lfloor\delta d\rfloor$
therefore has $L^p$ norm at most
$(p-1)^{k/2}e^{sk-td}\|G\|_p$ by Gaussian hypercontractivity
\cite{Nelson}. Choose $\delta=\delta_p>0$ so small that this
is at most $e^{-td/2}\|G\|_p$. For sufficiently large $d$ we have
$k\ge1$. Removing the projection and applying Theorem~\ref{thm:main}
to the remainder then yields
\[
 \|P_{1/d}G\|_p\le (e^{-2k/(pd)}+2e^{-td/2})\|G\|_p.
\]
For large $d$ this suffices. For bounded $d$, $G$ has mean zero,
so Theorem~\ref{thm:main} at cutoff one suffices. Since
$\|G\|_p=\|\mathsf S f\|_p$, this proves \eqref{eq:blockmain}.
\end{proof}

In particular, if linear dissipation fails along a sequence,
every symmetrization in blocks of size at least $d$ must have
vanishing relative $L^p$ norm, uniformly even after arbitrary
coordinate sign changes. For singleton blocks the comparison
retains the whole function but gives only order $\sqrt d$.

\subsection{What a single Gaussian encoding can preserve}\label{sec:encoding}
Could a more efficient partition of Gaussian space replace the
singleton construction? One way to extend the proof would be to
control the correlation loss at time $1/d$ simultaneously for all
unit vectors of Walsh degree $o(d)$. The next result gives the
optimal error for this step, even allowing randomized partitions.

Let $K$ be a probability kernel from a finite-dimensional Gaussian
space to the $n$-cube, taking Gaussian measure to uniform measure.
Thus $Kh(x)$ is the conditional expectation of $h$ under the
output law at $x$. The semigroup in the next display is Gaussian.
\begin{proposition}\label{prop:foam}
For $1\le k\le d\le n$,
\[
 \inf_K\ \sup_{\deg h\le k,\ \|h\|_2=1}
 \big(1-\langle Kh,P_{1/d}Kh\rangle\big)
 \asymp \min(1,k/\sqrt d)
\]
with absolute constants. The infimum allows arbitrary input dimension.
\end{proposition}
\begin{proof}
Taking the signs of independent Gaussian coordinates achieves the
upper bound. The probability of a sign change on one coordinate is
$\arccos(e^{-1/d})/\pi\le C/\sqrt d$ by Sheppard's formula
\cite[pp.~120--121]{OD}. Independence diagonalizes the pairing
in the Walsh basis. For $k=1$ this attains the exact optimum
$2\arccos(e^{-1/d})/\pi$. Indeed each $K\chi_{\{i\}}$ is centered and $[-1,1]$-valued.
By Borell's theorem \cite{Bor}, its noise stability is at most that
of the sign of one Gaussian coordinate \cite[Section~11.3]{OD}.

For the lower bound keep just $d$ output bits. Given a standard
Gaussian $X$, draw two conditionally independent sign vectors
$Y,Y'$ with common law $P_{1/(2d)}K$ at $X$, restricted to these
bits. Write $L$ for their Hamming distance. We claim
$\varepsilon=\mathbb E\min(1,L/\sqrt d)\ge c>0$.
Indeed put $m_i=\mathbb E[Y_i\mid X]$,
$v_i=\max(-1,\min(1,2m_i))$, and, with $\ell$ the Hamming distance,
\[
 b=\max_{a\in\{-1,1\}^d}\mathbb E[(1-\ell(a,Y)/\sqrt d)_+\mid X].
\]
Then $\mathbb E(1-b)\le\varepsilon$ by testing $a=Y'$ conditionally.
Let $\lambda$ rise linearly from zero at $b=0.8$ to one at $b=0.9$,
constant outside. When $\lambda>0$, at most $20\sqrt d(1-b)$
indices have $|m_i|\le1/2$. Indeed each such bit differs from a
maximizing center with probability at least $1/4$, of which at
most $1-b$ is outside radius $\sqrt d$. Inside, the conditional
expected distance counting zero outside is at most $\sqrt d(1-b)$.
Gaussian integration by parts gives
$\|\nabla P_t h\|_\infty\le\|h\|_\infty/\sqrt{1-e^{-2t}}$.
Thus $b,m_i$ are $C\sqrt d$-Lipschitz, and almost everywhere
differentiation gives
\begin{equation}\label{eq:cost}
 \mathbb E\left[\sqrt d|\nabla\lambda|+\lambda\sum_i|\nabla v_i|\right]
 \le C d\varepsilon,
\end{equation}
since $\Pr(b<0.9)\le10\varepsilon$.

Independently of $Y$ given $X=x$, draw signs $W$ with probabilities
\[
 Q_w(x)=\lambda(x)R_w(x)+(1-\lambda(x))2^{-d},\qquad
 R_w(x)=2^{-d}\prod_i(1+w_i v_i(x)/2).
\]
Since $m_i v_i\ge m_i^2$ and
$\sum_i\mathbb E(1-m_i^2)=2\mathbb E L\le2d\varepsilon$,
the average bit error between $W$ and $Y$ is at most
$1/4+C\varepsilon$. If $\varepsilon$ is sufficiently small this
is at most $1/3$. Write $I$ for mutual information in nats.
Then $I(W;X)\ge I(W;Y)\ge d(\log 2-h(1/3))$ by conditional
independence and uniformity of $Y$ (data processing and the binary
rate--distortion bound \cite[Section~2.8 and Theorem~10.3.1]{CT}).
Indeed the entropy of the
error vector is bounded by $d h(1/3)$ by subadditivity and
concavity of binary entropy $h$.

On the other hand, the entropy dissipation identity
\cite[Proposition~5.2.2]{BGL} together with $\nabla P_t=e^{-t}P_t\nabla$ gives
\[
 I(W;X)=\sum_w\operatorname{Ent}_\gamma(Q_w)
 =\int_0^\infty e^{-t}\sum_w
 \mathbb E\langle\nabla Q_w,P_t\nabla\log P_t Q_w\rangle\,dt .
\]
Here $\operatorname{Ent}_\gamma(h)=\mathbb E[h\log h]-
\mathbb E h\log\mathbb E h$ has derivative
$-\mathbb E\langle\nabla h,\nabla\log h\rangle$ along the flow.
The $Q_w$ are Lipschitz and lie in $[4^{-d},1]$. Hence
$|\nabla\log P_t Q_w|\le C\sqrt d/\sqrt{1-e^{-2t}}$.
Indeed this gradient is $e^{-t}/\sqrt{1-e^{-2t}}$ times the mean
of the Gaussian noise in Mehler's formula tilted by $Q_w$.
The squared mean is at most twice the relative entropy by testing
linear exponentials, and the density is bounded by $4^d$.

In $\nabla Q_w$ the coefficients of $\nabla\lambda$ have absolute
sum at most two. Those of $\lambda\nabla v_i$ have absolute sum
at most one and are opposite for $w$ and $w^{(i)}$. Pair these
terms. The log ratio $\log(P_t Q_w/P_t Q_{w^{(i)}})$ is bounded
in modulus by $\log 3$. Applied to it, $P_t\nabla$ has norm at
most $C/\sqrt{1-e^{-2t}}$ by integration by parts in the outer
Gaussian noise. Integrating and using \eqref{eq:cost} gives
$I(W;X)\le C d\varepsilon$, proving the claim.

Finally take $h$ to be the product of $k$ independent random
characters, each constant one with probability $1/2$ and otherwise
a uniformly chosen one of the $d$ coordinate functions.
Its degree is at most $k$. By self-adjointness the pairing is
$\mathbb E[h(Y)h(Y')]$, whose average over the choice of $h$ is
$\mathbb E(1-L/d)^k$. The claim and
$1-(1-u)^k\ge(1-e^{-1})\min(1,ku)$ give the lower bound.
\end{proof}

For a unit vector $h$, the correlation loss decomposes as
\[
 1-\langle Kh,P_{1/d}Kh\rangle
 = (1-\|Kh\|_2^2)+\langle Kh,(I-P_{1/d})Kh\rangle.
\]
The first term is the expected conditional variance of the output
value of $h$ given the Gaussian input. It vanishes for deterministic
encodings. The second term measures the heat dissipation of $Kh$.
At $k=\lceil\sqrt d\rceil$, every kernel has some Walsh character
of degree at most $k$ whose correlation loss is bounded away from
zero. On the cube the loss of any such character is at most $k/d$.
Thus no single kernel can compare these correlation losses up to
a universal factor for all low-degree inputs. A comparison tailored
to the particular nonlinear image $M_{p/2}(f)$ of a tail remains
possible.

\section{A spectral bound for arbitrary cube tails}\label{sec:schur}
We refine the bound of Cortooms \cite[Theorem~1]{C} by tracking
the magnitude separately.
Normalize a real $d$-tail by $\|f\|_p=1$ and put $H=M_{p/2}(f)$.
For a unit vector $u$ in the cube $L^2$, let $K(u)$ be the least
degree capturing all but $10^{-4}$ of its squared Walsh mass. Thus
\[
 K(u)=\min\{k\ge0:\|\Pi_{>k}u\|_2\le 1/100\},
 \qquad k=K(H),\quad \ell=K(|H|).
\]
Here $\Pi$ denotes Walsh projection and the minimum is over integers.
\begin{theorem}\label{thm:schur}
With $C$ absolute and $t\ge0$,
\begin{align}
 d &\le C\big(k+\ell(1+\log d)^2\big),\label{eq:quantiles}\\
 1-\|P_t f\|_p^p &\ge c_p\min\{1,t\max(k,\ell)\}.\label{eq:onestep}
\end{align}
In particular $\mathbb E[M_{p-1}(f) Df]\ge c_p d$ whenever
$\ell\le c d/(1+\log d)^2$ for a sufficiently small absolute $c$.
\end{theorem}
In general the two inequalities imply
$\|P_t f\|_p\le\exp(-c_p td/(1+\log d)^2)$ by differentiating
at zero and applying the resulting bound along the heat flow.
The stronger assertion for small $\ell$ uses only the input at
time zero. For such inputs \eqref{eq:onestep} gives a fixed drop
in norm by time $1/d$.

To see \eqref{eq:onestep}, the scalar inequality
\[
 |M_{p/2}(x)-M_{p/2}(y)|^2
 \le C_p\big(|x|^p-|y|^p-pM_{p-1}(y)(x-y)\big)
\]
follows by homogeneity and Taylor expansion at $x=y$.
Apply it on a stationary cube pair $(X,Y)$ at time $t$ with
$x=f(Y)$ and $y=P_t f(X)$. Conditional variance is bounded by
the squared error of any predictor from $X$, so for $u=H$ or
$|H|$ we have
\[
 C_p(1-\|P_t f\|_p^p)\ge 1-\|P_t u\|_2^2
 \ge 10^{-4}(1-e^{-2t K(u)})
\]
by Parseval and minimality of $K(u)$.

\subsection{A weight and its orthogonal decomposition}
Write $\mathcal T_j$ for the Walsh $j$-tail, $\mathcal T_0=L^2$,
$\mathcal T_{n+1}=0$. Set $z=\Pi_{\le k}H$, $v=\Pi_{\le \ell}|H|$
and $\alpha=1-2/p$. If $\ell>0$, put $R=2\ell$ and define
\[
 W=(R^{-a-b/2}D^a\nabla^b v)_{a,b\ge0},\qquad
 g=|W|,\qquad w=g^\alpha .
\]
Here $\nabla^b$ lists the ordered products of $b$ operators $D_i$,
with repetitions, and the norm on arrays is Euclidean. On a character of degree
$j$, exactly $j^b$ entries of $\nabla^b$ are nonzero, each equal to
that character. By Parseval, $\|g\|_2^2\le8/3$, since level $j\le \ell$ contributes
geometric factors with ratios $(j/R)^2$ and $j/R$. Vanishing of
all differences at any point would imply $v=0$ by expanding
the flips $I-2D_i$. Thus $g>0$. For $\ell=0$ take $R=0$,
$g=v$ constant and $w=g^\alpha$.

Decompose $z=\sum_{j=0}^n y_j$ orthogonally with
$y_j\in w\mathcal T_j\ominus w\mathcal T_{j+1}$, and put
$\pi_j=\|y_j\|_2^2/\|z\|_2^2$. We claim
\begin{equation}\label{eq:weightedtail}
 \sum_{j\ge d}\pi_j\ge 1/20.
\end{equation}
Indeed $\|wf\|_2\le\|g\|_2^\alpha\le\sqrt{8/3}$ by H\"older.
On $g<|H|/2$ we have $|H|\le2\big||H|-v\big|$ since $g\ge|v|$.
Hence
\[
 \langle H,wf\rangle=\mathbb E|H|^{2-\alpha}g^\alpha
 \ge2^{-\alpha}(1-4\cdot10^{-4}),\qquad
 \langle z,wf\rangle\ge 0.47.
\]
Use $wf\in w\mathcal T_d$ and Cauchy--Schwarz to obtain
\eqref{eq:weightedtail}. In particular for $\ell=0$ we get $k\ge d$.

\subsection{Summing the errors between levels}
Suppose $\ell>0$. Shifting indices in $W$ gives pointwise
$|\nabla W|^2\le Rg^2$ and $|DW|\le Rg$. Consequently
$|\nabla w|^2\le Rw^2$ and $|Dw|\le C Rw$. For the first bound
use $|u^\alpha-1|\le |u-1|$ for $u\ge0$.
For the second, the Taylor remainder of $|X|^\alpha$ at $X\ne0$,
evaluated at $Y$, is at most $C|X|^{\alpha-2}|Y-X|^2$ uniformly
in $0<\alpha<1$. Use the Hessian bound for $|Y-X|\le|X|/2$ and
the triangle inequality otherwise, then sum on edges.

Put $B=wDw^{-1}-D$ with weights acting by multiplication.
For $r(u)=(\langle u,Du\rangle+R\|u\|_2^2)^{1/2}$ the product
rule yields
\[
 B^*u=w^{-1}\Big(uDw-2\sum_i D_iw D_i u\Big),\qquad
 \|B^*u\|_2\le C\sqrt R\,r(u).
\]
Division of $y_j$ by $w$ gives a $j$-tail. Applying $D-j$
kills its degree-$j$ part, so $(D+B-j)y_j\in w\mathcal T_{j+1}$.
Hence $\langle y_j,(D+B)y_j\rangle=j\|y_j\|_2^2$. It follows by
factoring the difference of squares that
\[
 |r(y_j)-\sqrt{j+R}\|y_j\|_2|\le C\sqrt R\|y_j\|_2.
\]
If $u,u'$ are sums of $y_j$ over ordered groups, every index in
the first smaller than those in the second, then
$\langle u,(D+B)u'\rangle=0$. Thus
$|\langle u,Du'\rangle|\le C\sqrt R\,r(u)\|u'\|_2$, whence
\begin{equation}\label{eq:tree}
 \left|r(u+u')-\sqrt{r(u)^2+r(u')^2}\right|
 \le C\sqrt R\,\|u'\|_2 .
\end{equation}

We use the interval construction of Shannon--Fano--Elias coding
\cite[Section~5.9]{CT}. Arrange intervals of lengths $\pi_j>0$
consecutively in $[0,1)$ in increasing order of $j$. In each
select the dyadic interval of length in $(\pi_j/4,\pi_j/2]$
containing its midpoint. Bisect $[0,1)$
recursively, stopping at the selected intervals and discarding
branches containing none. A node represents the sum $u$ of the
$y_j$ below it. Set $a_u=\|u\|_2/\|z\|_2$.
For children $u_1,u_2$, counting an empty child as zero, we have $a_u^2=a_{u_1}^2+a_{u_2}^2$.
By Cauchy--Schwarz and \eqref{eq:tree},
\[
 a_{u_1}r(u_1)+a_{u_2}r(u_2)\le
 a_u r(u)+C\sqrt R\,\|z\|_2 a_u^2.
\]
Each leaf has depth at most $2+\log_2(1/\pi_j)$, so summing
these inequalities and using the single-level bound gives
\[
 A:=\sum_j\pi_j\sqrt j
 \le C\sqrt{k+R}+C\sqrt R\left(1+\sum_{\pi_j>0}\pi_j\log(1/\pi_j)\right).
\]
The entropy is at most $C+4\log(1+A)$ by comparison with the
probability proportional to $(1+j)^{-2}$ and Jensen's inequality
for $\log(1+\sqrt j)$.
By \eqref{eq:weightedtail}, $A\ge\sqrt d/20$.
Since $x/(1+\log(1+x))$ is increasing, either
$k\gtrsim d$ or $\sqrt d\lesssim\sqrt \ell(1+\log d)$.
This proves \eqref{eq:quantiles}.

\paragraph{A refinement.}
If $b$ indices $j\ge d$ carry total $\pi$-mass at least $1/40$,
one can replace $\log d$ in \eqref{eq:quantiles} by $\log b$.
Indeed separate those indices as singletons and leave the gaps
as groups. There are at most $2b+1$ groups. Bisect this ordered
list into almost equal halves recursively, using the same inequality
at each split. The sum of $a_u^2$ at any depth is at most one.
At the leaves retain only the chosen singletons on the left,
contributing at least $\|z\|_2(\sqrt d/40-C\sqrt R)$.
This gives $\sqrt d\lesssim\sqrt k+\sqrt \ell(1+\log b)$ and
in particular linear initial dissipation for bounded $b$.
Here the selected indices refer to weighted projections and may be
far apart. For ordinary Walsh spectrum in $[d,d+m]$, compare
the generator bound in \cite[Theorem~10]{EIC} and the heat bound
with prefactor depending on $m$ in \cite[Theorem~F]{Icube}.

\paragraph{The remaining question.}
A uniform bound $k\ge c_p d$ is equivalent to the linear scalar
heat estimate. Sufficiency follows from \eqref{eq:onestep}.
Conversely, for $t\ge0$,
\[
 1-\|P_t f\|_p
 \le 1-\langle M_{p-1}(f),P_t f\rangle
 \le 2(1-\langle H,P_t H\rangle)
 \le 2(tk+10^{-4}).
\]
For the middle inequality see \cite[(7)--(8)]{C}. Symmetrize
on a stationary pair and apply $(a-b)(M_{p-1}(a)-M_{p-1}(b))\le
2|M_{p/2}(a)-M_{p/2}(b)|^2$. For equal signs use the arithmetic
and geometric means on the cross terms, and for opposite signs
use Young's inequality. Linear decay makes the left side at least
$1/2$ at $t=C_p/d$, proving necessity. Our argument still allows
$k=o(d)$ when the magnitude has substantial higher levels and
the weighted projections in \eqref{eq:weightedtail} are spread
over many indices.

\end{document}